\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,microtype}
\usepackage{hyperref}
\definecolor{navy}{HTML}{104769}
\hypersetup{pdftitle={A Christmas Miracle: An 18.73438331492 to the power k Upper Bound for Three-Colour Ramsey Numbers},pdfauthor={Mahmoud Fakhry},colorlinks=true,allcolors=navy}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\base}{18.73438331492}
\newcommand{\rate}{0.9767868385}
\newcommand{\modul}[1]{\texttt{\small #1}}
\newcommand{\wholeplot}{\pdfliteral{q 0 0 141 141 re W n 0.32 w 0.11 0.25 0.32 RG 0.81 0.89 0.94 rg 0.00000 105.75000 m 35.25000 105.75000 l 0.00000 141.00000 l h B 0.81 0.89 0.94 rg 0.00000 105.75000 m 70.50000 70.50000 l 35.25000 105.75000 l h B 0.81 0.89 0.94 rg 35.25000 70.50000 m 70.50000 70.50000 l 0.00000 105.75000 l h B 0.81 0.89 0.94 rg 0.00000 70.50000 m 35.25000 70.50000 l 0.00000 105.75000 l h B 0.81 0.89 0.94 rg 70.50000 35.25000 m 105.75000 35.25000 l 70.50000 70.50000 l h B 0.81 0.89 0.94 rg 105.75000 17.62500 m 123.37500 17.62500 l 105.75000 35.25000 l h B 0.81 0.89 0.94 rg 123.37500 8.81250 m 132.18750 8.81250 l 123.37500 17.62500 l h B 0.81 0.89 0.94 rg 132.18750 4.40625 m 136.59375 4.40625 l 132.18750 8.81250 l h B 0.81 0.89 0.94 rg 132.18750 4.40625 m 141.00000 0.00000 l 136.59375 4.40625 l h B 0.81 0.89 0.94 rg 123.37500 8.81250 m 132.18750 4.40625 l 132.18750 8.81250 l h B 0.81 0.89 0.94 rg 105.75000 17.62500 m 123.37500 8.81250 l 123.37500 17.62500 l h B 0.81 0.89 0.94 rg 70.50000 35.25000 m 105.75000 17.62500 l 105.75000 35.25000 l h B 0.81 0.89 0.94 rg 0.00000 70.50000 m 70.50000 52.87500 l 70.50000 70.50000 l h B 0.81 0.89 0.94 rg 0.00000 70.50000 m 70.50000 35.25000 l 70.50000 52.87500 l h B 0.81 0.89 0.94 rg 35.25000 35.25000 m 70.50000 35.25000 l 0.00000 70.50000 l h B 0.81 0.89 0.94 rg 70.50000 17.62500 m 70.50000 35.25000 l 35.25000 35.25000 l h B 0.81 0.89 0.94 rg 52.87500 17.62500 m 70.50000 17.62500 l 35.25000 35.25000 l h B 0.81 0.89 0.94 rg 70.50000 0.00000 m 70.50000 17.62500 l 52.87500 17.62500 l h B 0.81 0.89 0.94 rg 70.50000 17.62500 m 105.75000 17.62500 l 70.50000 35.25000 l h B 0.81 0.89 0.94 rg 88.12500 8.81250 m 105.75000 17.62500 l 70.50000 17.62500 l h B 0.81 0.89 0.94 rg 70.50000 0.00000 m 88.12500 8.81250 l 70.50000 17.62500 l h B 0.81 0.89 0.94 rg 123.37500 0.00000 m 123.37500 8.81250 l 105.75000 17.62500 l h B 0.81 0.89 0.94 rg 123.37500 0.00000 m 141.00000 0.00000 l 123.37500 8.81250 l h B 0.81 0.89 0.94 rg 105.75000 0.00000 m 123.37500 0.00000 l 105.75000 17.62500 l h B 0.81 0.89 0.94 rg 88.12500 8.81250 m 105.75000 0.00000 l 105.75000 17.62500 l h B 0.81 0.89 0.94 rg 70.50000 0.00000 m 105.75000 0.00000 l 88.12500 8.81250 l h B 0.81 0.89 0.94 rg 0.00000 52.87500 m 35.25000 35.25000 l 0.00000 70.50000 l h B 0.81 0.89 0.94 rg 0.00000 35.25000 m 35.25000 35.25000 l 0.00000 52.87500 l h B 0.81 0.89 0.94 rg 35.25000 17.62500 m 52.87500 17.62500 l 35.25000 35.25000 l h B 0.81 0.89 0.94 rg 35.25000 17.62500 m 70.50000 0.00000 l 52.87500 17.62500 l h B 0.81 0.89 0.94 rg 0.00000 35.25000 m 35.25000 17.62500 l 35.25000 35.25000 l h B 0.81 0.89 0.94 rg 17.62500 17.62500 m 35.25000 17.62500 l 0.00000 35.25000 l h B 0.81 0.89 0.94 rg 35.25000 0.00000 m 35.25000 17.62500 l 17.62500 17.62500 l h B 0.81 0.89 0.94 rg 35.25000 0.00000 m 70.50000 0.00000 l 35.25000 17.62500 l h B 0.81 0.89 0.94 rg 0.00000 26.43750 m 17.62500 17.62500 l 0.00000 35.25000 l h B 0.81 0.89 0.94 rg 0.00000 17.62500 m 17.62500 17.62500 l 0.00000 26.43750 l h B 0.81 0.89 0.94 rg 17.62500 8.81250 m 35.25000 0.00000 l 17.62500 17.62500 l h B 0.81 0.89 0.94 rg 0.00000 17.62500 m 17.62500 8.81250 l 17.62500 17.62500 l h B 0.81 0.89 0.94 rg 8.81250 8.81250 m 17.62500 8.81250 l 0.00000 17.62500 l h B 0.81 0.89 0.94 rg 17.62500 0.00000 m 17.62500 8.81250 l 8.81250 8.81250 l h B 0.81 0.89 0.94 rg 17.62500 0.00000 m 35.25000 0.00000 l 17.62500 8.81250 l h B 0.81 0.89 0.94 rg 0.00000 8.81250 m 8.81250 8.81250 l 0.00000 17.62500 l h B 0.81 0.89 0.94 rg 0.00000 8.81250 m 17.62500 0.00000 l 8.81250 8.81250 l h B 0.81 0.89 0.94 rg 4.40625 4.40625 m 8.81250 4.40625 l 0.00000 8.81250 l h B 0.81 0.89 0.94 rg 8.81250 0.00000 m 8.81250 4.40625 l 4.40625 4.40625 l h B 0.81 0.89 0.94 rg 8.81250 0.00000 m 17.62500 0.00000 l 8.81250 4.40625 l h B 0.81 0.89 0.94 rg 0.00000 6.60938 m 4.40625 4.40625 l 0.00000 8.81250 l h B 0.81 0.89 0.94 rg 2.20312 4.40625 m 4.40625 4.40625 l 0.00000 6.60938 l h B 0.81 0.89 0.94 rg 0.00000 5.50781 m 2.20312 4.40625 l 0.00000 6.60938 l h B 0.81 0.89 0.94 rg 0.55078 4.95703 m 1.10156 4.95703 l 0.00000 5.50781 l h B 0.81 0.89 0.94 rg 0.00000 5.47339 m 0.06885 5.43896 l 0.00000 5.50781 l h B 0.81 0.89 0.94 rg 0.03442 5.43896 m 0.06885 5.43896 l 0.00000 5.47339 l h B 0.81 0.89 0.94 rg 0.00000 5.46478 m 0.01721 5.45618 l 0.00000 5.47339 l h B 0.02 0.45 0.41 rg 0.00000 5.45618 m 0.01721 5.45618 l 0.00000 5.46478 l h B 0.02 0.45 0.41 rg 0.00000 5.45618 m 0.03442 5.43896 l 0.01721 5.45618 l h B 0.02 0.45 0.41 rg 0.00000 5.43896 m 0.03442 5.43896 l 0.00000 5.45618 l h B 0.02 0.45 0.41 rg 0.00000 5.43896 m 0.13770 5.37012 l 0.06885 5.43896 l h B 0.02 0.45 0.41 rg 0.00000 5.37012 m 0.13770 5.37012 l 0.00000 5.43896 l h B 0.02 0.45 0.41 rg 0.00000 5.37012 m 0.27539 5.23242 l 0.13770 5.37012 l h B 0.02 0.45 0.41 rg 0.00000 5.23242 m 0.27539 5.23242 l 0.00000 5.37012 l h B 0.02 0.45 0.41 rg 0.00000 5.23242 m 0.55078 4.95703 l 0.27539 5.23242 l h B 0.02 0.45 0.41 rg 0.13770 5.09473 m 0.27539 5.09473 l 0.00000 5.23242 l h B 0.02 0.45 0.41 rg 0.00000 5.16357 m 0.13770 5.09473 l 0.00000 5.23242 l h B 0.02 0.45 0.41 rg 0.00000 5.09473 m 0.13770 5.09473 l 0.00000 5.16357 l h B 0.02 0.45 0.41 rg 0.00000 4.95703 m 0.27539 5.09473 l 0.00000 5.09473 l h B 0.02 0.45 0.41 rg 0.00000 4.95703 m 0.55078 4.95703 l 0.27539 5.09473 l h B 0.02 0.45 0.41 rg 0.55078 4.68164 m 0.55078 4.95703 l 0.00000 4.95703 l h B 0.02 0.45 0.41 rg 0.55078 4.68164 m 1.10156 4.95703 l 0.55078 4.95703 l h B 0.02 0.45 0.41 rg 0.00000 4.40625 m 0.55078 4.68164 l 0.00000 4.95703 l h B 0.81 0.89 0.94 rg 1.10156 4.40625 m 2.20312 4.40625 l 1.10156 4.95703 l h B 0.02 0.45 0.41 rg 0.55078 4.68164 m 1.10156 4.40625 l 1.10156 4.95703 l h B 0.02 0.45 0.41 rg 0.00000 4.40625 m 1.10156 4.40625 l 0.55078 4.68164 l h B 0.81 0.89 0.94 rg 4.40625 2.20312 m 8.81250 0.00000 l 4.40625 4.40625 l h B 0.81 0.89 0.94 rg 2.20312 3.30469 m 4.40625 2.20312 l 4.40625 4.40625 l h B 0.81 0.89 0.94 rg 2.20312 4.40625 m 2.20312 3.30469 l 4.40625 4.40625 l h B 0.02 0.45 0.41 rg 1.10156 3.85547 m 2.20312 3.85547 l 2.20312 4.40625 l h B 0.02 0.45 0.41 rg 1.10156 3.85547 m 2.20312 3.30469 l 2.20312 3.85547 l h B 0.02 0.45 0.41 rg 0.00000 4.40625 m 1.10156 3.85547 l 2.20312 4.40625 l h B 0.02 0.45 0.41 rg 1.10156 3.30469 m 2.20312 3.30469 l 0.00000 4.40625 l h B 0.02 0.45 0.41 rg 2.20312 2.20312 m 2.20312 3.30469 l 1.10156 3.30469 l h B 0.02 0.45 0.41 rg 2.20312 2.20312 m 4.40625 2.20312 l 2.20312 3.30469 l h B 0.02 0.45 0.41 rg 4.40625 1.10156 m 4.40625 2.20312 l 2.20312 2.20312 l h B 0.02 0.45 0.41 rg 4.40625 0.00000 m 4.40625 1.10156 l 2.20312 2.20312 l h B 0.81 0.89 0.94 rg 6.60938 0.00000 m 8.81250 0.00000 l 4.40625 2.20312 l h B 0.81 0.89 0.94 rg 4.40625 1.10156 m 6.60938 0.00000 l 4.40625 2.20312 l h B 0.02 0.45 0.41 rg 4.40625 0.00000 m 6.60938 0.00000 l 4.40625 1.10156 l h B 0.02 0.45 0.41 rg 0.00000 3.30469 m 1.10156 3.30469 l 0.00000 4.40625 l h B 0.02 0.45 0.41 rg 0.00000 3.30469 m 2.20312 2.20312 l 1.10156 3.30469 l h B 0.02 0.45 0.41 rg 0.00000 2.20312 m 2.20312 2.20312 l 0.00000 3.30469 l h B 0.02 0.45 0.41 rg 0.00000 2.20312 m 4.40625 0.00000 l 2.20312 2.20312 l h B 0.02 0.45 0.41 rg 0.00000 0.00000 m 2.20312 1.10156 l 0.00000 2.20312 l h B 0.02 0.45 0.41 rg 2.20312 0.00000 m 4.40625 0.00000 l 2.20312 1.10156 l h B 0.02 0.45 0.41 rg 0.00000 0.00000 m 2.20312 0.00000 l 2.20312 1.10156 l h B Q}}
\newcommand{\zoomplot}{\pdfliteral{q 0 0 141 141 re W n 0.32 w 0.11 0.25 0.32 RG 0.81 0.89 0.94 rg 0.00000 1692.00000 m 564.00000 1692.00000 l 0.00000 2256.00000 l h B 0.81 0.89 0.94 rg 0.00000 1692.00000 m 1128.00000 1128.00000 l 564.00000 1692.00000 l h B 0.81 0.89 0.94 rg 564.00000 1128.00000 m 1128.00000 1128.00000 l 0.00000 1692.00000 l h B 0.81 0.89 0.94 rg 0.00000 1128.00000 m 564.00000 1128.00000 l 0.00000 1692.00000 l h B 0.81 0.89 0.94 rg 1128.00000 564.00000 m 1692.00000 564.00000 l 1128.00000 1128.00000 l h B 0.81 0.89 0.94 rg 1692.00000 282.00000 m 1974.00000 282.00000 l 1692.00000 564.00000 l h B 0.81 0.89 0.94 rg 1974.00000 141.00000 m 2115.00000 141.00000 l 1974.00000 282.00000 l h B 0.81 0.89 0.94 rg 2115.00000 70.50000 m 2185.50000 70.50000 l 2115.00000 141.00000 l h B 0.81 0.89 0.94 rg 2115.00000 70.50000 m 2256.00000 0.00000 l 2185.50000 70.50000 l h B 0.81 0.89 0.94 rg 1974.00000 141.00000 m 2115.00000 70.50000 l 2115.00000 141.00000 l h B 0.81 0.89 0.94 rg 1692.00000 282.00000 m 1974.00000 141.00000 l 1974.00000 282.00000 l h B 0.81 0.89 0.94 rg 1128.00000 564.00000 m 1692.00000 282.00000 l 1692.00000 564.00000 l h B 0.81 0.89 0.94 rg 0.00000 1128.00000 m 1128.00000 846.00000 l 1128.00000 1128.00000 l h B 0.81 0.89 0.94 rg 0.00000 1128.00000 m 1128.00000 564.00000 l 1128.00000 846.00000 l h B 0.81 0.89 0.94 rg 564.00000 564.00000 m 1128.00000 564.00000 l 0.00000 1128.00000 l h B 0.81 0.89 0.94 rg 1128.00000 282.00000 m 1128.00000 564.00000 l 564.00000 564.00000 l h B 0.81 0.89 0.94 rg 846.00000 282.00000 m 1128.00000 282.00000 l 564.00000 564.00000 l h B 0.81 0.89 0.94 rg 1128.00000 0.00000 m 1128.00000 282.00000 l 846.00000 282.00000 l h B 0.81 0.89 0.94 rg 1128.00000 282.00000 m 1692.00000 282.00000 l 1128.00000 564.00000 l h B 0.81 0.89 0.94 rg 1410.00000 141.00000 m 1692.00000 282.00000 l 1128.00000 282.00000 l h B 0.81 0.89 0.94 rg 1128.00000 0.00000 m 1410.00000 141.00000 l 1128.00000 282.00000 l h B 0.81 0.89 0.94 rg 1974.00000 0.00000 m 1974.00000 141.00000 l 1692.00000 282.00000 l h B 0.81 0.89 0.94 rg 1974.00000 0.00000 m 2256.00000 0.00000 l 1974.00000 141.00000 l h B 0.81 0.89 0.94 rg 1692.00000 0.00000 m 1974.00000 0.00000 l 1692.00000 282.00000 l h B 0.81 0.89 0.94 rg 1410.00000 141.00000 m 1692.00000 0.00000 l 1692.00000 282.00000 l h B 0.81 0.89 0.94 rg 1128.00000 0.00000 m 1692.00000 0.00000 l 1410.00000 141.00000 l h B 0.81 0.89 0.94 rg 0.00000 846.00000 m 564.00000 564.00000 l 0.00000 1128.00000 l h B 0.81 0.89 0.94 rg 0.00000 564.00000 m 564.00000 564.00000 l 0.00000 846.00000 l h B 0.81 0.89 0.94 rg 564.00000 282.00000 m 846.00000 282.00000 l 564.00000 564.00000 l h B 0.81 0.89 0.94 rg 564.00000 282.00000 m 1128.00000 0.00000 l 846.00000 282.00000 l h B 0.81 0.89 0.94 rg 0.00000 564.00000 m 564.00000 282.00000 l 564.00000 564.00000 l h B 0.81 0.89 0.94 rg 282.00000 282.00000 m 564.00000 282.00000 l 0.00000 564.00000 l h B 0.81 0.89 0.94 rg 564.00000 0.00000 m 564.00000 282.00000 l 282.00000 282.00000 l h B 0.81 0.89 0.94 rg 564.00000 0.00000 m 1128.00000 0.00000 l 564.00000 282.00000 l h B 0.81 0.89 0.94 rg 0.00000 423.00000 m 282.00000 282.00000 l 0.00000 564.00000 l h B 0.81 0.89 0.94 rg 0.00000 282.00000 m 282.00000 282.00000 l 0.00000 423.00000 l h B 0.81 0.89 0.94 rg 282.00000 141.00000 m 564.00000 0.00000 l 282.00000 282.00000 l h B 0.81 0.89 0.94 rg 0.00000 282.00000 m 282.00000 141.00000 l 282.00000 282.00000 l h B 0.81 0.89 0.94 rg 141.00000 141.00000 m 282.00000 141.00000 l 0.00000 282.00000 l h B 0.81 0.89 0.94 rg 282.00000 0.00000 m 282.00000 141.00000 l 141.00000 141.00000 l h B 0.81 0.89 0.94 rg 282.00000 0.00000 m 564.00000 0.00000 l 282.00000 141.00000 l h B 0.81 0.89 0.94 rg 0.00000 141.00000 m 141.00000 141.00000 l 0.00000 282.00000 l h B 0.81 0.89 0.94 rg 0.00000 141.00000 m 282.00000 0.00000 l 141.00000 141.00000 l h B 0.81 0.89 0.94 rg 70.50000 70.50000 m 141.00000 70.50000 l 0.00000 141.00000 l h B 0.81 0.89 0.94 rg 141.00000 0.00000 m 141.00000 70.50000 l 70.50000 70.50000 l h B 0.81 0.89 0.94 rg 141.00000 0.00000 m 282.00000 0.00000 l 141.00000 70.50000 l h B 0.81 0.89 0.94 rg 0.00000 105.75000 m 70.50000 70.50000 l 0.00000 141.00000 l h B 0.81 0.89 0.94 rg 35.25000 70.50000 m 70.50000 70.50000 l 0.00000 105.75000 l h B 0.81 0.89 0.94 rg 0.00000 88.12500 m 35.25000 70.50000 l 0.00000 105.75000 l h B 0.81 0.89 0.94 rg 8.81250 79.31250 m 17.62500 79.31250 l 0.00000 88.12500 l h B 0.81 0.89 0.94 rg 0.00000 87.57422 m 1.10156 87.02344 l 0.00000 88.12500 l h B 0.81 0.89 0.94 rg 0.55078 87.02344 m 1.10156 87.02344 l 0.00000 87.57422 l h B 0.81 0.89 0.94 rg 0.00000 87.43652 m 0.27539 87.29883 l 0.00000 87.57422 l h B 0.02 0.45 0.41 rg 0.00000 87.29883 m 0.27539 87.29883 l 0.00000 87.43652 l h B 0.02 0.45 0.41 rg 0.00000 87.29883 m 0.55078 87.02344 l 0.27539 87.29883 l h B 0.02 0.45 0.41 rg 0.00000 87.02344 m 0.55078 87.02344 l 0.00000 87.29883 l h B 0.02 0.45 0.41 rg 0.00000 87.02344 m 2.20312 85.92188 l 1.10156 87.02344 l h B 0.02 0.45 0.41 rg 0.00000 85.92188 m 2.20312 85.92188 l 0.00000 87.02344 l h B 0.02 0.45 0.41 rg 0.00000 85.92188 m 4.40625 83.71875 l 2.20312 85.92188 l h B 0.02 0.45 0.41 rg 0.00000 83.71875 m 4.40625 83.71875 l 0.00000 85.92188 l h B 0.02 0.45 0.41 rg 0.00000 83.71875 m 8.81250 79.31250 l 4.40625 83.71875 l h B 0.02 0.45 0.41 rg 2.20312 81.51562 m 4.40625 81.51562 l 0.00000 83.71875 l h B 0.02 0.45 0.41 rg 0.00000 82.61719 m 2.20312 81.51562 l 0.00000 83.71875 l h B 0.02 0.45 0.41 rg 0.00000 81.51562 m 2.20312 81.51562 l 0.00000 82.61719 l h B 0.02 0.45 0.41 rg 0.00000 79.31250 m 4.40625 81.51562 l 0.00000 81.51562 l h B 0.02 0.45 0.41 rg 0.00000 79.31250 m 8.81250 79.31250 l 4.40625 81.51562 l h B 0.02 0.45 0.41 rg 8.81250 74.90625 m 8.81250 79.31250 l 0.00000 79.31250 l h B 0.02 0.45 0.41 rg 8.81250 74.90625 m 17.62500 79.31250 l 8.81250 79.31250 l h B 0.02 0.45 0.41 rg 0.00000 70.50000 m 8.81250 74.90625 l 0.00000 79.31250 l h B 0.81 0.89 0.94 rg 17.62500 70.50000 m 35.25000 70.50000 l 17.62500 79.31250 l h B 0.02 0.45 0.41 rg 8.81250 74.90625 m 17.62500 70.50000 l 17.62500 79.31250 l h B 0.02 0.45 0.41 rg 0.00000 70.50000 m 17.62500 70.50000 l 8.81250 74.90625 l h B 0.81 0.89 0.94 rg 70.50000 35.25000 m 141.00000 0.00000 l 70.50000 70.50000 l h B 0.81 0.89 0.94 rg 35.25000 52.87500 m 70.50000 35.25000 l 70.50000 70.50000 l h B 0.81 0.89 0.94 rg 35.25000 70.50000 m 35.25000 52.87500 l 70.50000 70.50000 l h B 0.02 0.45 0.41 rg 17.62500 61.68750 m 35.25000 61.68750 l 35.25000 70.50000 l h B 0.02 0.45 0.41 rg 17.62500 61.68750 m 35.25000 52.87500 l 35.25000 61.68750 l h B 0.02 0.45 0.41 rg 0.00000 70.50000 m 17.62500 61.68750 l 35.25000 70.50000 l h B 0.02 0.45 0.41 rg 17.62500 52.87500 m 35.25000 52.87500 l 0.00000 70.50000 l h B 0.02 0.45 0.41 rg 35.25000 35.25000 m 35.25000 52.87500 l 17.62500 52.87500 l h B 0.02 0.45 0.41 rg 35.25000 35.25000 m 70.50000 35.25000 l 35.25000 52.87500 l h B 0.02 0.45 0.41 rg 70.50000 17.62500 m 70.50000 35.25000 l 35.25000 35.25000 l h B 0.02 0.45 0.41 rg 70.50000 0.00000 m 70.50000 17.62500 l 35.25000 35.25000 l h B 0.81 0.89 0.94 rg 105.75000 0.00000 m 141.00000 0.00000 l 70.50000 35.25000 l h B 0.81 0.89 0.94 rg 70.50000 17.62500 m 105.75000 0.00000 l 70.50000 35.25000 l h B 0.02 0.45 0.41 rg 70.50000 0.00000 m 105.75000 0.00000 l 70.50000 17.62500 l h B 0.02 0.45 0.41 rg 0.00000 52.87500 m 17.62500 52.87500 l 0.00000 70.50000 l h B 0.02 0.45 0.41 rg 0.00000 52.87500 m 35.25000 35.25000 l 17.62500 52.87500 l h B 0.02 0.45 0.41 rg 0.00000 35.25000 m 35.25000 35.25000 l 0.00000 52.87500 l h B 0.02 0.45 0.41 rg 0.00000 35.25000 m 70.50000 0.00000 l 35.25000 35.25000 l h B 0.02 0.45 0.41 rg 0.00000 0.00000 m 35.25000 17.62500 l 0.00000 35.25000 l h B 0.02 0.45 0.41 rg 35.25000 0.00000 m 70.50000 0.00000 l 35.25000 17.62500 l h B 0.02 0.45 0.41 rg 0.00000 0.00000 m 35.25000 0.00000 l 35.25000 17.62500 l h B Q}}

\begin{document}
\begin{center}
{\Large\bfseries\color{navy} A Christmas Miracle: An $\base^k$ Upper Bound\\[3pt]
for Three-Colour Ramsey Numbers\par}
\vspace{9pt}
{\large Mahmoud Fakhry\par}
University of Nevada, Reno\\
\href{mailto:kfakhry@unr.edu}{\texttt{kfakhry@unr.edu}}
\end{center}
\begin{abstract}
We prove that $\log R(a,b,c)\le \rate(a+b+c)+O(1)$ uniformly in the three
clique orders. In particular, $R(k,k,k)<\base^k$ for all sufficiently large $k$.
We refine Lebedev's family of simultaneous affine estimates by inserting
intermediate estimates for two active colours. None of the added estimates
improves the diagonal bound directly. Their use in other estimates lowers the
cost at equal orders. Near equal colour degrees we also use a positive
polynomial obtained by averaging translated copies of a degree-nine polynomial
after a linear change of variables. The proof and finite certificates are
formalized in Lean.
\end{abstract}
\section{The problem}
Let $R(a,b,c)$ be the least $N$ such that every red, blue and green colouring
of the edges of $K_N$ contains a red $K_a$, a blue $K_b$ or a green $K_c$.
Write $R_3(k)=R(k,k,k)$. All logarithms are natural.

\begin{theorem}\label{main}
There is an absolute constant $C$ such that for all positive integers $a,b,c$,
\[
 \log R(a,b,c)\le \rate(a+b+c)+C.
\]
Consequently $\limsup_{k\to\infty}R_3(k)^{1/k}\le e^{2.9303605155}<\base$,
and $R_3(k)<\base^k$ for all sufficiently large $k$.
\end{theorem}

Lebedev \cite[Theorem 1.1]{leb} obtained the coefficient $0.97706$ by proving
many affine estimates simultaneously. Our coefficient reduces the diagonal
logarithmic rate from $2.93118$ to $2.9303605155$. We describe two changes
to the finite comparison that produce this decrease.

For a positive triple $u$ we call an estimate of the form
$\log R(a,b,c)\le u\cdot(a,b,c)+O(1)$ a \emph{support}. The role of a support
can be easy to miss if one examines only the sum of its entries.
For example, one of our supports is
\[
 (0.72508373986990,\ 0.72508373986990,\ 1.94375).
\]
Its entries sum to more than $3.39$. We use the two small entries to pay for
part of the comparison at a different support. This is the mechanism by
which estimates that are weak at equal orders can improve the diagonal rate.

\newpage
\section{Simultaneous affine estimates}
Let $U$ be a finite nonempty family of positive triples, closed under coordinate
permutations. Write
\[
 F_U(k)=\min_{u\in U} u\cdot k,\qquad
 D(u)=\{p\in\mathbb R_{\ge0}^3:\ \textstyle\sum_i p_i=1,\ p_i\le e^{-u_i}\}.
\]
Here $k=(k_1,k_2,k_3)$ is a vector of orders. Outside $D(u)$ a single colour
neighbourhood is large enough to pay for a one-unit reduction of its target.

For $p\in D(u)$ choose active colours $J$ with thresholds $0<x_j\le p_j$.
For every $j\in J$ let $h_j$ be a nonnegative combination of at most three
members of $U$ with total weight $t_j>0$. Choose $v\in U$ and $q\ge0$.
The prices $a_i>0$ must satisfy
\begin{equation}\label{budget}
 a_i+qv_i+\sum_{j\in J\setminus\{i\}}(h_j)_i
 \le \Big(1+q+\sum_{j\in J}t_j\Big)u_i,\qquad
 (h_j)_j\le a_j\quad(j\in J).
\end{equation}
For arguments in the logarithmic domain write
\[
 D_x(z)=(x+(1-x)z)\log(1-z+z/x)+(1-x)(1-z)\log(1-z).
\]

\begin{proposition}[Simultaneous comparison]\label{close}
Suppose every $p\in D(u)$ for every $u\in U$ admits \eqref{budget} and one
of the strict tests below or in Section~\ref{three}, after relabelling colours.
Then $\log R(k_1,k_2,k_3)\le F_U(k)+O(1)$ uniformly in the positive orders.
\end{proposition}
\begin{proof}
We use the simultaneous induction of \cite[Sections 2--4]{leb}.
The local implications for the three tests are \modul{first\_sound},
\modul{pair\_sound} and \modul{third\_sound} in the formalization.
For the last one we verify the additional polynomial comparison in
Section~\ref{three}. Each implication gives a neighbourhood of $p$ on which
the local comparison holds. Compactness and the finiteness of $U$ make the
error constant uniform. In a graph of order $n$ the normalized degrees sum
to $1-1/n$. Adding $1/n$ to one coordinate puts the centre on the simplex,
and the neighbourhoods absorb the discrepancy for large $n$.

For clarity, the induction is on the sum of the orders. At the current
target choose a minimizing $u$. The other support $v$ at that same target
satisfies $v\cdot k\ge u\cdot k$, which permits the term of weight $q$
in \eqref{budget}. The residual graphs use smaller targets. Thus references
among supports may form cycles. The closure argument is formalized in
\modul{close\_uniform}. Passing from the order of an avoiding graph to the
least winning order changes the constant by at most $\log 3$ after increasing
it to be nonnegative.
\end{proof}

\paragraph{One active colour.}
Take $J=\{1\}$, $x=x_1>1/20$, $x<1$, $t=t_1$ and $0<y,z<1$. Require
\[
 a_1+t\log x>-\log(1-y)+y(1-z)/z,\qquad
 e^{-a_2}+e^{-a_3}<y e^{(1-y)(1-z)-tD_x(z)}.
\]
\newpage
\paragraph{Two active colours.}
Let $J=\{1,2\}$, $x_i>0.27$ and $t_1+t_2<8$. For one of the six tuples
$(\theta,\beta,g,Q_0)$ in \modul{constants} (in the namespace
\modul{Page.Affine}) require
\begin{equation}\label{two}
 \sum_{i=1}^2 e^{-a_i-t_i\log x_i+t_{3-i}D_{x_{3-i}}(\theta)}
 +g\exp\Big(-a_3+\sum_{i=1}^2t_iD_{x_i}(\beta)\Big)
 +\frac{4\cdot2^8}{10^{11}}<Q_0 .
\end{equation}
The tuples are those of the compact formal certificate in \cite{leb}.
The pointwise polynomial estimates for them are unchanged.

\section{Refining the two-colour supports}
Start from the support $(b_0,b_0,2.425)$ with $b_0=0.66520040924352$.
For $1\le r\le464$ insert the supports
\[
 u_r=(b_r,b_r,S_r),\qquad S_r=2.425-r/640.
\]
To explain the choice of step, take $v=u_{r-1}$ in \eqref{budget}. Writing
$\delta=S_{r-1}-S_r$ and $\lambda=(b_r-b_{r-1})/\delta$, we have
\[
 q(u_r-v)=(q\delta)(\lambda,\lambda,-1).
\]
For fixed $\lambda$ the exchange between the first two prices and the last
one depends on $q$ only through $q\delta$. We can therefore reduce $\delta$
while searching for weights on the same scale. We solve for a slope on each
interval of the degree range, take the largest proposed slope and round
$b_r$ up. The verification uses only the final rational data.

\begin{center}\small
\begin{tabular}{@{}rrr@{}}
\toprule
$S$ & Earlier $b$ at step $1/160$ & Refined $b$ at step $1/640$\\
\midrule
2.10000 &0.70208431216473&0.70202719491868\\
1.94375 &0.72516546291234&0.72508373986990\\
1.75000 &0.76141135754033&0.76129385958542\\
1.70000 &0.77247473322589&0.77234700377232\\
\bottomrule
\end{tabular}
\end{center}

Both columns are retained in the certificate. At $S=1.94375$ a unit of
weight moved to the new row saves $0.00008172304244$ in two coordinates.
In fact $\min_{1\le r\le464}(2b_r+S_r)=3.24469400754464$, so every
improvement from these rows at the diagonal is indirect.

\begin{lemma}\label{compress}
A nonnegative combination of finitely many triples can be replaced by a
combination of at most three of them of the same total weight whose value
is no larger in any coordinate.
\end{lemma}
\begin{proof}
Choose four terms with positive weights $w_i$ and form the matrix with
columns $(1,v_i)$, where $v_i$ are their triples. If it is singular, take
a nonzero null vector $z$. Otherwise solve for $z$ with right-hand side
$(0,-1,-1,-1)$. In either case $\sum_i z_i=0$ and $z$ has both signs.
Adding $\min_{z_i<0}w_i/(-z_i)$ times $z$ to the weights removes at least
one term and increases no component. Iterate.
\end{proof}
The lemma preserves the $t_j$ in \eqref{two} and relaxes the budget.
We used this reduction, in particular, in the third interval of row 4294.

\newpage
\section{A comparison near equal degrees}\label{three}
Take $J=\{1,2,3\}$, $x_i=p_i$, $p_1\ge p_2\ge p_3>0.24$ and
$\sum_i t_i<14$. Write $L_i=a_i+t_i\log p_i$,
$H_i(z)=\sum_{j\ne i}t_jD_{p_j}(z)$ and $\epsilon=8\cdot2^{14}/10^{14}$.
We use either of two tests. For the first let $s=(0.075,0,0)$ and set
\[
 \begin{aligned}
 B_i&=0.292\cdot0.075+0.708s_i+H_i(0.292)-L_i,\\
 E_i&=-0.300s_i+t_iD_{p_i}(-0.300),\qquad
 G_i=0.785(0.075-s_i)+H_i(0.785).
 \end{aligned}
\]
The first test, from \cite{leb}, is
\[
 \sum_i\big[e^{B_i}+e^{E_i}(0.0000395+0.0000005e^{G_i})\big]
 +\epsilon<0.73667037281372667904.
\]
For the second, use the following parameters.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
$r$ & $h_r$ & $\alpha_r$ & $\beta_r$\\
\midrule
1 & $0.0423480730$ & $1$ & $0.2920280368$\\
2 & $-10.146671016$ & $-0.29999562$ & $-0.0000075$\\
3 & $-14.474658762$ & $-0.29995637$ & $0.785000664$\\
\bottomrule
\end{tabular}
\end{center}
With $C_*=0.738610939646$, the second test is
\begin{equation}\label{new}
 \sum_i\left[e^{h_1+H_i(\beta_1)-L_i}
    +\sum_{r=2}^3 e^{h_r+t_iD_{p_i}(\alpha_r)+H_i(\beta_r)}\right]
    +\epsilon<C_*.
\end{equation}

Let $Q$ be the degree-nine polynomial in \cite[Section 4.3]{leb} with the
normalization of \modul{AffData}. Let $M$ have diagonal $0.9999854$ and
off-diagonal $0.000025$. With $y=Mx$ and indices modulo three set
\[
 Q_{a,b}(x)=\tfrac13\sum_i Q(y_i+a,y_{i+1}+b,y_{i+2}+b),\quad
 P=0.9988Q_{-0.0154115,0.0112258}+0.0012Q_{-1.4886664,-1.6}.
\]
\begin{lemma}\label{poly}
All $220$ coefficients of $P-C_*$ through total degree nine are positive.
For $\|x\|_\infty\le500$ and every $c$,
\[
 P(x)\le W_1(x,c)+\sum_i\sum_{r=2}^3 W_r(x,i),\qquad
 W_r(x,i)=\exp\Big(h_r+\alpha_r x_i+\beta_r\sum_{j\ne i}x_j\Big).
\]
For $R\ge500$ and $\|x\|_\infty\le R$ we have $P(x)\le4R^9$.
\end{lemma}
\begin{proof}
Exact expansion gives the coefficient signs and a sum of coefficients of
$P-C_*$ below $3$. The integer identity and inequalities are certified in
\modul{ShearCompare} and \modul{ShearGram}. Bounding each monomial by $R^9$
gives the last assertion. Nonnegative coefficients also imply that applying
$P-C_*$ entrywise to three Gram matrices preserves positive semidefiniteness,
by the Schur product theorem.

For the exponential bound, $\|Mx\|_\infty\le500.0177$ on the stated cube.
Both translated samples lie in the cube of radius $510$ used in
\modul{ShearWide}. Apply the slice comparison for $Q$ to each sample,
permuting the distinguished coordinate back to $c$. A term of slopes
$(u,v,v)$ acquires slopes
\[
 (0.9999854u+0.00005v,\quad 0.000025u+1.0000104v,\quad
 0.000025u+1.0000104v).
\]
The three original slope pairs are $(1,0.292)$, $(-0.300,0)$ and
$(-0.300,0.785)$. The new pairs are exactly $(\alpha_r,\beta_r)$ above.
In particular the leading slope is still one.

The shift $0.075$ in the original comparison acts on the distinguished
coordinate. Averaging the three choices multiplies a term by
\[
 T_{a,b}(u,v)=\tfrac13\big(e^{u(a+0.075)+2vb}+2e^{ub+v(a+0.075+b)}\big).
\]
Average these factors with the two weights of $P$. For the three slope
pairs, multiply the results by $1$, $0.0000395$ and $0.0000005$,
respectively. The three numbers are at most $e^{h_1},e^{h_2},e^{h_3}$,
as checked by directed exponential bounds in \modul{ShearCoeff}.
This proves the asserted estimate.
\end{proof}

The comparison of \cite[Section 4.3]{leb} uses eight additional signed
exponentials to dominate the degree-nine growth outside the cube. Their
price is covered by $\epsilon$. Lemma~\ref{poly} supplies the positivity,
growth and local bound needed for the same argument. Charging the primary
term to colour $i$ gives $h_1+H_i(\beta_1)-L_i$ in the exponent.
The other two terms are paid in every colour, giving precisely \eqref{new}.
This implication is checked in \modul{AffineCubic}.

\section{Verification of the finite covering}
The table contains $4,467$ triples before taking permutations. Index zero
is $(d,d,d)$ with $d=\rate$. For the one-colour rows the last two caps
give a lower bound on the first degree. Five regions are empty. For each
remaining row a fixed threshold below that lower bound suffices.

For $(b,b,S)$ the first two degrees sum to at least $1-e^{-S}$. Reduce
them proportionately to a fixed rational sum $s<1-e^{-S}$. Putting the
larger coordinate first gives thresholds $(x,s-x)$ with $s/2\le x\le H$,
where $H>e^{-b}$. The certificate partitions $[s/2,H]$ into closed
intervals. For fixed weights and prices the left side of \eqref{two} is
convex in $x$, so it suffices to check both endpoints. Indeed, writing
$m=x+(1-x)z$, direct differentiation gives
\[
 \frac{d^2}{dx^2}D_x(z)=\frac{z^2}{x^2m}\ge0.
\]
Together with convexity of $-\log x$, this also proves convexity of
the two three-colour tests after expanding the products of exponentials.

\newpage
For index zero choose $h=0.3765189738>e^{-d}$. The ordered degree region is
contained in the triangle with vertices
\[
 (1/3,1/3,1/3),\qquad (h,(1-h)/2,(1-h)/2),\qquad (h,h,1-2h).
\]
Every point has $p_3\ge1-2h>0.24$. We bisect edges at rational midpoints
and use one test with fixed weights and prices on each resulting triangle.
The three vertex checks then prove the inequality on the whole triangle.

\begin{center}
\setlength{\unitlength}{1bp}
\begin{picture}(394,166)
\put(15,17){\wholeplot}
\put(226,17){\zoomplot}
\put(15,17){\pdfliteral{q 0.80 0.30 0.09 RG 0.9 w 0 0 8.8125 8.8125 re S Q}}
\put(14,4){\scriptsize$0$}\put(153,4){\scriptsize$1$}\put(3,151){\scriptsize$1$}
\put(224,4){\scriptsize$0$}\put(358,4){\scriptsize$1/16$}\put(202,151){\scriptsize$1/16$}
\put(83,4){\scriptsize$u$}\put(4,86){\scriptsize$v$}
\put(294,4){\scriptsize$u$}\put(214,86){\scriptsize$v$}
\end{picture}\par
\small Figure 1. The ordered triangle and a $16$-fold enlargement at equal degrees.\\
$u=2(p_1-p_2)/(3h-1)$ and $v=(p_2-p_3)/(3h-1)$. Dark triangles use \eqref{new}.
\end{center}
The second comparison is used on $34$ of the $93$ triangles. Their combined
area is $239591/134217728$ of the ordered triangle, about $0.179\%$.
The other $59$ use the original comparison. The logarithms needed at the
vertices use only $91$ distinct degree coordinates.

\begin{center}\small
\begin{tabular}{@{}lrl@{}}
\toprule
Indices & Rows & Verification\\
\midrule
$1$--$1237$, $1589$--$4002$ & $3651$ & $3646$ active tests and $5$ empty regions\\
$1238$--$1588$, $4003$--$4466$ & $815$ & $8417$ intervals and $16834$ endpoints\\
$0$ & $1$ & $93$ triangles and $279$ vertex occurrences\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Proof of Theorem~\ref{main}]
The support coordinates and $q$ have denominator $10^{14}$, the weights
$10^{28}$ and the prices $10^{42}$. Integer arithmetic checks
\eqref{budget}. Directed bounds on logarithms and exponentials certify
the strict tests, including an extra $10^{-10}$ beyond $\epsilon$ at
every three-colour vertex. The matching endpoints and midpoint subdivision
prove coverage. Proposition~\ref{close} applied at index zero gives the
claimed uniform estimate. Putting $a=b=c=k$, dividing by $k$ and taking
the upper limit yields the stated root bound. The strict inequality
$e^{2.9303605155}<\base$ absorbs the constant for sufficiently large $k$.
\end{proof}

\newpage
\paragraph{Lean statements.}
The \href{https://github.com/MahmoudFakhry/ChristmasRamsey/tree/30b9e69d58ee4a2ac1dcf2d78c206002899823d6}{Lean 4.37.1 formalization (GitHub commit \texttt{30b9e69})}
proves three statements in the namespace \modul{ChristmasRamsey}.
For each positive target triple, \modul{uniform} exhibits a winning order
satisfying the logarithmic bound of Theorem~\ref{main}, with one constant
for all triples. The least winning order therefore satisfies the same bound.
The declaration \modul{growth} gives the upper limit and the strict numerical
inequality.

The declaration \modul{diagonal} quantifies over all symmetric maps
$f:[n]\times[n]\to\{0,1,2\}$. For all sufficiently large $k$ and every
$n\ge\lfloor\base^k\rfloor$ it produces a set of exactly $k$ vertices
whose distinct pairs receive a common colour. This formulation imposes
no restriction on the distribution of colour degrees. The proof does
not give an explicit starting value of $k$.

\paragraph{Reproducibility.}
The repository pins the toolchain and includes 114 modules from
\href{https://github.com/Farland-science/three-color-ramsey/tree/dc307427f06f22a2e295e8b32c5641366d1895e8/lean}{Lebedev's Lean port}
of the development in \cite{leb}. Run \modul{lake exe cache get} and
\modul{lake build} from the repository root.
The module \modul{ChristmasChallenge} states the targets with intentional
placeholders. The proofs are in \modul{ChristmasSolution}.
The module \modul{ChristmasAffineBook} contains the support table.
\modul{ChristmasExtraData} combines the $464$ additional supports.
\modul{ChristmasAffinePatches} checks the subdivision,
\modul{ChristmasAffinePrices} checks the vertex tests, and
\modul{ChristmasAffineAssemble} combines the three cases.

The proof uses the integer witnesses directly. Numerical optimization
was used to find them. The local axiom audit of the final declarations
reports only \modul{propext}, \modul{Classical.choice} and
\modul{Quot.sound}. This commit passed
\href{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/52422790623}{Palomar's mechanical verification}
on 29 December 2026 (UTC).
\paragraph{Acknowledgment.}
The proof builds on Nikita Lebedev's simultaneous comparison and Lean
development. OpenAI Codex assisted with developing the arguments,
searching for certificates, writing and checking the Lean formalization,
and drafting the manuscript.

\end{document}